\documentclass[11pt,a4paper,oneside]{article}
\ifdefined\pdfinfoomitdate\pdfinfoomitdate=1\fi
\ifdefined\pdftrailerid\pdftrailerid{}\fi
\ifdefined\pdfsuppressptexinfo\pdfsuppressptexinfo=15\fi
\usepackage[T1]{fontenc}
\usepackage[utf8]{inputenc}
\usepackage{lmodern,amsmath,amssymb,amsthm,mathtools}
\usepackage[a4paper,textwidth=143mm,textheight=222mm,centering,headheight=15pt,headsep=8mm,footskip=11mm]{geometry}
\usepackage{microtype,booktabs,array,enumitem,xcolor,fancyhdr,tikz}
\usetikzlibrary{arrows.meta,positioning}
\usepackage{hyperref}
\definecolor{ink}{RGB}{23,49,77}
\definecolor{teal}{RGB}{0,93,88}
\definecolor{pale}{RGB}{235,245,243}
\hypersetup{colorlinks=true,linkcolor=ink,citecolor=teal,urlcolor=teal,
pdftitle={Epimorphisms onto fixed finite groups},
pdfsubject={Decision and counting problems for finitely presented groups},
pdfauthor={},pdfcreator={LaTeX},bookmarksopen=true,bookmarksnumbered=true}
\setlist{itemsep=3pt,topsep=5pt}
\numberwithin{equation}{section}
\newtheorem{thm}{Theorem}[section]
\newtheorem{prop}[thm]{Proposition}
\newtheorem{lem}[thm]{Lemma}
\newtheorem{cor}[thm]{Corollary}
\theoremstyle{definition}
\newtheorem{defn}[thm]{Definition}
\newtheorem{ex}[thm]{Example}
\newtheorem{rem}[thm]{Remark}

\newcommand{\Z}{\mathbb Z}
\newcommand{\F}{\mathbb F}
\newcommand{\PP}{\mathsf P}
\newcommand{\NP}{\mathsf{NP}}
\newcommand{\FP}{\mathsf{FP}}
\newcommand{\shP}{\#\mathsf P}
\newcommand{\C}{\mathcal C}
\newcommand{\I}{\mathcal I}
\newcommand{\R}{\mathcal R}
\newcommand{\D}{\mathcal D}
\newcommand{\eps}{\varepsilon}
\newcommand{\onto}{\twoheadrightarrow}
\newcommand{\ang}[1]{\langle #1\rangle}

\newcommand{\cH}{\#\mathrm{Hom}}
\newcommand{\cE}{\#\mathrm{Epi}}
\DeclareMathOperator{\Hom}{Hom}
\DeclareMathOperator{\Epi}{Epi}
\DeclareMathOperator{\Aut}{Aut}
\DeclareMathOperator{\im}{im}
\DeclareMathOperator{\supp}{supp}

\DeclareMathOperator{\rank}{rank}

\newcommand{\arxiv}[1]{\href{https://arxiv.org/abs/#1}{arXiv:#1}}
\newcommand{\doi}[1]{\href{https://doi.org/#1}{doi:#1}}
\begin{document}
\thispagestyle{plain}
\begin{center}
{\color{teal}\rule{\linewidth}{1.1pt}}\par
\vspace{6mm}
{\LARGE\bfseries\color{ink} Epimorphisms onto fixed finite groups\par}
\vspace{3mm}
{\large Decision, counting and normal subgroups of fixed index\par}
\vspace{6mm}
{\normalsize David Ganz \quad {\small(contributor)}\par}
\vspace{2mm}
{\small No human authorship claimed\par}
\vspace{5mm}
{\color{teal}\rule{\linewidth}{0.45pt}}
\end{center}
\begin{abstract}
Given a finite presentation of a group $\Gamma$ and a fixed finite group $H$, we prove that deciding whether $\Gamma$ surjects onto $H$ is in $\mathrm{P}$ for abelian $H$ and is $\mathrm{NP}$-complete for every nonabelian $H$. This answers the question of Elder, Shen and Weiß for the dihedral group of order eight. Existence of a nontrivial homomorphism has a different boundary, between solvable and nonsolvable targets. For any fixed order bound we encode Boolean circuits by commutator identities. For an unsatisfiable circuit every image in a group within the bound is abelian. For a satisfiable circuit the same presentation maps onto every group within the bound.

For nonabelian $H$, counting epimorphisms and counting homomorphisms are $\#\mathrm{P}$-complete under one-query metric reductions. For the latter problem this refines the Turing reduction of Samperton and Weiß. We express the number of surjections as a positive multiple of a binomial polynomial in the number of satisfying assignments. Its coefficients count internal direct product decompositions of $H/Z(H)$ with commuting inverse images, weighted by the numbers of generating tuples of the factors. For each fixed index, existence of a normal subgroup is polynomial-time decidable if all groups of that order are nilpotent and is $\mathrm{NP}$-complete otherwise. For exact counting the boundary is whether all groups of that order are abelian. We give parsimonious reductions for every square-free index admitting a nonabelian group, and for index $24$ even on finite solvable sources.
\end{abstract}


\medskip
\noindent{\small\textbf{Provenance.} AI systems developed the arguments, wrote the manuscript and assisted with literature searches and proof checks under the contributor's direction. The arguments are informal. No formal verification or independent expert review is claimed.}
\clearpage

\section{Introduction}\label{sec:intro}

How much of a fixed finite group can one see in a presentation? A list of generator images that satisfies every relator always exists, since the identity tuple works. Requiring even one nonidentity image gives one decision problem. Requiring the images to generate the target gives another. For the symmetric group $S_3$, the first question reduces to linear algebra over two prime fields. The second is $\NP$-complete. The same contrast holds for the dihedral group $D_8$ of order eight.

Fix a finite group $H$ once and for all. The input is an explicit finite presentation of a group $\Gamma$, which may be infinite. Write $\Hom(\Gamma,H)$ for the homomorphisms and $\Epi(\Gamma,H)$ for the surjective ones. We count maps individually. Distinct maps count separately even when they differ by conjugation in $H$. The four questions in Table~\ref{tab:main} are the finite-presentation cases of the list in Samperton and Weiß~\cite[\S1.6]{SW}.

\begin{thm}[Fixed targets]\label{thm:main}
For each fixed finite group $H$ the classifications in Table~\ref{tab:main} hold. Decision completeness uses deterministic polynomial-time many-one reductions. Counting completeness uses polynomial-time metric reductions with a single count query.
\end{thm}

\begin{table}[ht]
\centering
\small
\renewcommand{\arraystretch}{1.21}
\begin{tabular}{@{}p{.43\linewidth}p{.225\linewidth}p{.27\linewidth}@{}}
\toprule
Problem & Easy targets & Hard targets\\
\midrule
Nontrivial homomorphism & solvable, $\PP$ & nonsolvable, $\NP$-complete\\
Epimorphism & abelian, $\PP$ & nonabelian, $\NP$-complete\\
Number of homomorphisms & abelian, $\FP$ & nonabelian, $\shP$-complete\\
Number of epimorphisms & abelian, $\FP$ & nonabelian, $\shP$-complete\\
\bottomrule
\end{tabular}
\caption{The target is fixed in every row. The all-map counting classification under Turing reductions is due to Samperton and Weiß~\cite[Theorem 1]{SW}.}\label{tab:main}
\end{table}

In particular, the surjection result answers Open Question~4.1 of Elder, Shen and Weiß~\cite[p.~8]{ESW} in the $\NP$-hard direction. Section~\ref{sec:small} gives a second proof for $D_8$, in which the source is a finite group of class two and every surjection restricts to an isomorphism on the same specified copy of $D_8$. The quaternion group $Q_8$ admits the analogous construction.

\subsection{Which part of the reduction carries the information?}

Let $C$ be a Boolean circuit. We associate a generator to each of several labels at each small set of wires. A satisfying assignment switches the generator on exactly when all wires of the set are true. The commutator of two switched elements is switched by the union of the two sets. This imposes the circuit equations without naming any element of the target.

The converse is the difficult direction. An arbitrary map may send the generators to elements that bear little resemblance to the proposed switches. A nonabelian image nevertheless provides a nonidentity table of commutators. The table has boundedly many distinct rows, although its indices run over all small subsets of an unbounded set of wires. We show that adjoining a wire defines an idempotent map on row classes. A maximal choice among row classes with nonidentity value then recovers a satisfying assignment.

\begin{thm}[Simultaneous gap]\label{thm:gap}
Fix $m\ge 2$. There is a polynomial-time map $C\mapsto\Gamma_C$ to finite presentations, with every relator a product of at most three commutators or their inverses, with the following properties.
\begin{enumerate}[label=\textup{(\roman*)}]
\item If $C$ is satisfiable, $\Gamma_C$ maps onto every group of order at most $m$.
\item Otherwise, every homomorphism from $\Gamma_C$ to any group $K$ with $[K:Z(K)]\le m$ has abelian image.
\end{enumerate}
The second conclusion also holds for infinite $K$ of the indicated central index.
\end{thm}

Counting requires retaining all the alternatives that a single maximal row would discard. A generating assignment in $H$ induces commuting projections on $H/Z(H)$. The simultaneous factors correspond to \emph{distinct} satisfying assignments. Their full preimages in $H$ commute across factors, a stronger condition than commutation in the quotient. This is essential even when the quotient is elementary abelian.

For a nonabelian subgroup $L\le H$, let $c$ denote the number of satisfying assignments, $N$ the number of generators and $Q=L/Z(L)$. The resulting formula is
\begin{equation}\label{eq:intro}
 |\Epi(\Gamma_C,L)|=u_N(L)\!
       \sum_{r=1}^{\lfloor\log_2 |Q|\rfloor}D_r(L,m)\binom cr ,
\end{equation}
where $m\ge |H|$. The factor $u_N(L)>0$ counts generating lifts of a generating tuple modulo the center. The integers $D_r(L,m)$ are independent of $C$ and $D_1(L,m)>0$. Their definition and proof occupy Sections~\ref{sec:split} and~\ref{sec:count}. The same presentation thus gives a decision reduction and an invertible count transformation.

\subsection{Further consequences}

We also classify the two counting problems on perfect sources, and classify existence, counting and thresholds for normal subgroups of fixed index. In particular, at index eight a unary threshold has a polynomial-time test, while a binary threshold is $\mathsf{PP}$-complete. At index six the count can equal the number of satisfying inputs exactly. For index $24$ we obtain the same equality with an additional restriction on the source. There is a finite solvable group, given by a presentation of polynomial length in $C$, with exactly $c$ normal subgroups of that index. Each such quotient is a split extension of $Q_8$ by a cyclic group of order three. This construction uses neither a variable target nor a count normalization.

Section~\ref{sec:context} locates the results in the literature and separates the reduction types. Sections~\ref{sec:rows} and~\ref{sec:decision} prove the decisions. Sections~\ref{sec:split}--\ref{sec:perfect} handle counts and perfect sources. Sections~\ref{sec:applications}--\ref{sec:index} treat index counts, multiplication constraints and the explicit small quotients.

\section{Models and earlier results}\label{sec:context}

\subsection{Presentation length and reductions}

Write $\Gamma=\ang{X\mid R}$. The generator list is explicit, including generators absent from all relators. Each relator is a word in the listed generators and their formal inverses. Input length includes the generator names and all letters of the words. A fixed target can be built into the algorithm by its finite multiplication table. The degree of a polynomial time bound may depend on that target. General background on presentations and finite group algorithms is in Lyndon and Schupp~\cite{LS} and Holt, Eick and O'Brien~\cite{HEO}.

A homomorphism is specified uniquely by the ordered list of generator images satisfying all relators. For fixed $H$, testing these relations, checking nontriviality and computing the subgroup generated by a tuple take polynomial time. Encode each group element by a unique bit string and reject unused codes. This proves the two $\NP$ and two $\shP$ upper bounds. All count values have $O(1+|X|\log |H|)$ bits.

We use Boolean circuits with two-input AND and unary NOT, one output and a specified set of input wires. The question is whether the output can be one. An assignment to the inputs determines every internal wire. We count input assignments, including arbitrary values of unused inputs. Constants can be synthesized from an input and its negation. Zero-input circuits can instead be handled directly. A fresh dummy bit, if introduced, can be forced to one in the final conjunction. By the verifier simulation behind Cook's theorem~\cite{Cook}, circuit satisfiability is $\NP$-complete. Its counting version is parsimoniously complete for Valiant's class $\shP$~\cite{Val}. Indeed one builds a deterministic verifier circuit on the fixed-length witness bits. If a machine uses fewer nondeterministic bits on some paths, require unused bits to be zero. This creates exactly one satisfying input per accepting path.

For functions, $f$ reduces to $g$ by a \emph{metric reduction} if $f(x)=b(x,g(a(x)))$ with $a,b$ polynomial-time functions~\cite{Krentel}. Only one call is made, and its argument is independent of its answer. A parsimonious reduction has $f(x)=g(a(x))$. The distinction is necessary. The all-map count is always positive. Moreover $\Aut(H)$ acts freely by postcomposition on epimorphisms, so a nontrivial automorphism group forces divisibility of the epimorphism count. A reduction producing exactly a given number of kernels can therefore convey more information than a parsimonious reduction to a map count could in this setting.

\subsection{Fixed quotients and equations}

Kuperberg and Samperton~\cite{KS} proved hardness for fixed nonabelian simple groups, with the strong source restriction of fundamental groups of homology three-spheres. Their reduction ensures that every nontrivial map surjects. Their work on knots and links~\cite{KSlinks} treats additional topological constraints. The present source presentations are unrestricted unless a separate restriction is proved. We derive no hardness statement for three-manifold inputs.

Friedl and Löh~\cite{FL} studied decidability for virtually abelian targets. Elder, Shen and Weiß~\cite{ESWvirtual} studied complexity when the target varies in specified classes. Their fixed-target theorem for non-nilpotent dihedral groups~\cite[Theorem A]{ESW} leaves the $2$-power case, beginning with $D_8$. Our proof is uniform in its method over fixed finite targets. Its polynomial bound is for each fixed target separately. Grochow, Srivastava and Thakkar~\cite{GST} study epimorphism algorithms for finite groups supplied by multiplication tables. Even when our source is finite, its elements need not be listed, and writing the table can take exponential space in the presentation length.

The distinction between equations with coefficients and presentations is equally important. Goldmann and Russell~\cite{GR} treat systems of equations over finite groups with constants, and Nordh and Jonsson~\cite{NJ} study the corresponding counting setting for semigroups. See also Larose and Zádori~\cite{LZ} on polynomial equations over finite algebras, Idziak, Kawałek, Krzaczkowski and Weiß~\cite{IKKW} on single equations, and Larrauri and Živný~\cite{LaZ} on promise equations. In a group presentation the labels on our generators have no prescribed values in the target. Even imposing an entire group table leaves the trivial map available.

\subsection{Counting and the role of one query}

The fixed-template viewpoint has precedents in the graph homomorphism dichotomies of Hell and Nešetřil~\cite{HN} and Dyer and Greenhill~\cite{DG}. Samperton and Weiß~\cite[Theorem 1]{SW} proved the general $\cH$ classification for finite presentations under Turing reductions, using the counting constraint theorem of Bulatov and Dalmau~\cite{BD}. In \S1.6 they distinguished the other three problems in Table~\ref{tab:main}. In \S1.5 they also report work of Chlopecki and Samperton on counting maps into $D_8$ from tensor-encoded groups of class two, via symmetric bilinear systems over $\F_2$. We give separate proofs for the epimorphism question, for the number of kernels and for the index-$24$ construction. None uses the announced result as a premise.

The following elementary observation is useful for separating the previously available counting consequences from the role of formula~\eqref{eq:intro}.

\begin{prop}[Free generators]\label{prop:free}
For a fixed finite target, the number of all homomorphisms reduces by one metric query to the number of epimorphisms to that same target.
\end{prop}
\begin{proof}
The trivial target is immediate. Put $h=|H|>1$ and let $n$ be the number of source generators. Adjoin $t$ free generators, obtaining $\Gamma*F_t$. Each original map has $h^t$ extensions. Every nonsurjective extension lands in a proper subgroup, so
\[
 0\le |\Hom(\Gamma,H)|-
       \frac{|\Epi(\Gamma*F_t,H)|}{h^t}
 \le h^n\sum_{B<H}\left(\frac{|B|}{h}\right)^t.
\]
Each ratio is at most $1/2$, and $H$ has at most $2^h$ subgroups. Take $t=n\lceil\log_2 h\rceil+h+1$ and round the fraction upwards.
\end{proof}

Thus Turing hardness of $\cE$ already follows from the all-map theorem of~\cite{SW}. The extra free generators can themselves generate the target on a negative instance. The proof does not preserve emptiness. Our reduction preserves emptiness for epimorphisms and gives metric hardness for both counts. We also compute the dependence on the circuit count explicitly. The subgroup inversion used below belongs to the tradition of P.~Hall~\cite{Hall}, Gaschütz~\cite{Gaschutz} and Brown~\cite{Brown}. For a different approach to counting epimorphisms onto finite solvable groups via group extensions see Matei and Suciu~\cite{MS}.

\subsection{Polynomial-time cases}\label{subsec:easy}

All maps into an abelian group factor through $\Gamma_{\rm ab}$. The exponent-sum matrix of the relators gives an integer presentation of that abelianization. Use polynomial-time Smith form~\cite{KB}. For each finite cyclic summand of order $a$, the number of choices for its generator image in an abelian group $B$ is $|\{b\in B:b^a=1\}|$. Each free summand contributes $|B|$. Multiplication gives the number of all maps. In increasing order of subgroups use
\begin{equation}\label{eq:sub}
 |\Epi(\Gamma,B)|=|\Hom(\Gamma,B)|-\sum_{A<B}|\Epi(\Gamma,A)|.
\end{equation}
The sum is over actual subgroups. There are constantly many, and all numbers have polynomial bit length. Testing the last count for positivity gives the epimorphism decision.

For a finite solvable target $H$, a nontrivial image $L$ is solvable and has nontrivial abelianization. Hence $\Gamma$ maps onto $C_p$ for some prime divisor $p$ of $|H|$. Conversely $H$ contains a subgroup of order $p$ for every such prime. Testing for nonzero linear maps from the abelianization to these prime fields suffices. This argument also covers $H=1$, when there are no primes to test.

\section{A bounded table of commutators}\label{sec:rows}

The main combinatorial point is that a truncated table of unions with boundedly many distinct rows already admits well-defined operations of adjoining a wire. We prove this directly by exhibiting a forest in any purported counterexample.

Let $I$ be a finite set. Write $\I_d=\{A\subseteq I:|A|\le d\}$ and $Ai=A\cup\{i\}$. Fix $m\ge2$ and $d=m+2$. Consider a map
\[
              M: \I_d\times\I_d\longrightarrow \Omega
\]
where $\Omega$ is any set. Assume that there are at most $m$ distinct rows and that
\begin{equation}\label{eq:union}
 A\cup B=A'\cup B'\quad\Longrightarrow\quad
 M(A,B)=M(A',B').
\end{equation}
This condition includes unions larger than $d$. Write $[A]$ for the full row of $A$, comparing all columns in $\I_d$, and $\R$ for the set of distinct rows.

\begin{lem}[Adjoining an index]\label{lem:shift}
If $[A]=[B]$ and $|A|,|B|<d$, then $[Ai]=[Bi]$ for every $i\in I$.
\end{lem}
\begin{proof}
Suppose column $C$ separates the two shifted rows. If $|Ci|\le d$, then
\[
 M(Ai,C)=M(A,Ci)=M(B,Ci)=M(Bi,C),
\]
a contradiction. Thus $|C|=d$ and $i\notin C$. Set $U=Ci$. For each $j\in U$ put an edge between $[Aj]$ and $[Bj]$ on vertex set $\R$, and put $C_j=U\setminus\{j\}$. The value at column $C_j$ distinguishes the endpoints of edge $j$, since
\[
 M(Aj,C_j)=M(Ai,C)\ne M(Bi,C)=M(Bj,C_j).
\]
For every other edge $k$, the same column has equal endpoint values. Indeed $k\in C_j$, whence
\[
 M(Ak,C_j)=M(A,C_j)=M(B,C_j)=M(Bk,C_j).
\]
A path avoiding edge $j$ therefore cannot connect its endpoints. Every edge is a bridge. In particular there are no loops or parallel edges. A forest on at most $m$ vertices has at most $m-1$ edges, whereas $|U|=d+1$.
\end{proof}

\begin{lem}[Row operations]\label{lem:rowop}
Each row has a representative of size at most $m-1$. There are commuting idempotent maps $T_i:\R\to\R$ satisfying $T_i[A]=[Ai]$ whenever $|A|<d$. In particular, for $T_A=\prod_{i\in A}T_i$ and $A\in\I_d$ one has $T_A[\varnothing]=[A]$.
\end{lem}
\begin{proof}
Choose a smallest representative $A$ and insert its elements one at a time. If two prefixes have equal rows, omit the intervening insertions and append the remaining elements. Lemma~\ref{lem:shift} ensures that the result has the same row as $A$, contradicting minimality. The $|A|+1$ prefixes, including the empty prefix, therefore have distinct rows.

Define $T_i$ by using any such short representative. Lemma~\ref{lem:shift} gives independence and the stated action on all representatives of size below $d$. Starting with a short representative, two insertions stay within the bound. Commutativity and idempotence thus follow from union. Successive insertions starting at the empty set give the last assertion.
\end{proof}

Suppose now that $\Omega$ is a group, written multiplicatively. Write $v([A])=M(A,\varnothing)$ and also $v(A)=v([A])$.

\begin{lem}[A nonidentity value]\label{lem:small}
If some entry of $M$ differs from the identity, then $v(A)\ne1$ for some $A\in\I_d$.
\end{lem}
\begin{proof}
Choose a nonidentity entry with union $U$ of least cardinality $r$. Suppose $r>d$. For each $d$-subset $A$ of $U$, the column $U\setminus A$ has size at most $d$ because $r\le2d$. In that column the entry at $A$ is nonidentity. Every other $d$-subset of $U$ misses an element of $A$ even after union with this column, and hence gives identity. This yields $\binom rd\ge d+1>m$ different rows. Thus $r\le d$ and \eqref{eq:union} gives $v(U)\ne1$.
\end{proof}

\subsection{Extracting a Boolean assignment}

Let $I$ be the wires of a circuit $C$, including input wires and output $o$. A table as above satisfies the \emph{gate equations} if for each $A\in\I_{d-2}$ it obeys
\begin{equation}\label{eq:gates}
\begin{aligned}
 v(A\cup\{i,j\}) &=v(Ak) &&\text{for an AND gate } k=i\wedge j,\\
 v(Ai)\,v(Ak) &=v(A) &&\text{for a NOT gate } k=\neg i,\\
 v(Ao)&=v(A) &&\text{at the output}.
\end{aligned}
\end{equation}
No commuting assumption is made on elements of $\Omega$.

\begin{prop}[Extraction]\label{prop:extract}
Under \eqref{eq:union} and \eqref{eq:gates}, a nonidentity entry of $M$ implies that $C$ has a satisfying assignment.
\end{prop}
\begin{proof}
Partially order $\R$ by $x\le y$ if $y=T_Ax$ for some $A\subseteq I$. Empty products give reflexivity and products give transitivity. If $y=Px$ and $x=Qy$ for products of the $T_i$, then $y=PQP x=QP x=x$ by Lemma~\ref{lem:rowop}. This proves antisymmetry.

Choose $x$ maximal among rows with $v(x)\ne1$, possible by Lemma~\ref{lem:small}. Put $g=v(x)$. Define $b_i=1$ exactly if $T_i x=x$, and set $b_i=0$ otherwise. For any $J\subseteq I$,
\begin{equation}\label{eq:switch}
 v(T_J x)=
 \begin{cases}
 g&\text{if all }b_i=1\text{ for }i\in J,\\
 1&\text{otherwise}.
 \end{cases}
\end{equation}
In fact $x\le T_i x\le T_Jx$ whenever $i\in J$, so the product fixes $x$ exactly when every factor does. Any strict increase has identity value by maximality.

Use \eqref{eq:gates} at a shortest representative of $x$, of size at most $m-1\le d-2$. The first line forces $b_k=b_i b_j$. The second forces exactly one of $b_i,b_k$ to be one, since $1\ne g$ and $g^2\ne g$ in every group. The last forces $b_o=1$. Thus the input bits extend to a correct evaluation with true output.
\end{proof}

\begin{rem}
Two different boundary issues occur here. The forest argument handles a distinguishing column at the maximum allowed size. Lemma~\ref{lem:small} handles a nonidentity entry whose two indices have an oversized union. Checking only the identities for unions of size at most $d$ would leave both steps unsupported.
\end{rem}

\section{Decision problems}\label{sec:decision}

We use the convention $[a,b]=a^{-1}b^{-1}ab$ for group commutators. A row $[A]$ in Section~\ref{sec:rows} has only one argument, so the two notations are distinct.

\subsection{Presentations made from commutators}

Take a nonempty label set $J$ and one generator $x_{A,g}$ for each $A\in\I_d$ and $g\in J$. For every ordered pair of labels introduce the notation
\[
               M_{g,h}(A,B)=[x_{A,g},x_{B,h}].
\]
These are words in the generators. There are no new generators for table entries. Impose the union identities \eqref{eq:union} for every pair of equal unions, and impose \eqref{eq:gates} with $v(A)=M_{g,h}(A,\varnothing)$, in each case for every $g,h\in J$. An equality of words is imposed by multiplying the left side by the inverse of the right. Denote this presentation by $\C(C,m,J)$, and its presented group by the same symbol. All relators are products of at most three commutators or their inverses.

If $n=|I|$, the number of subsets is at most $(1+n)^d$. Even listing all quadruples of subsets and retaining the union identities takes polynomial time in the circuit length for fixed $m$ and fixed $J$. Each index is a list of at most $d$ wire names. The relators have bounded length in generator letters. This size bound is not intended to be uniform polynomial time in $m$.

\begin{proof}[Proof of Theorem~\ref{thm:gap}]
Use $J=\{1,\ldots,m\}$ and $\Gamma_C=\C(C,m,J)$. Given a satisfying assignment $b$ to the wires and a target $K$ of order at most $m$, choose a generating $m$-tuple $(a_g)_{g\in J}$, allowing repetitions. Set
\begin{equation}\label{eq:generator}
        x_{A,g}\longmapsto
        \begin{cases}
        a_g&A\subseteq\supp b,\\
        1&\text{otherwise},
        \end{cases}
        \qquad \supp b=\{i:b_i=1\}.
\end{equation}
The commutator at $(A,B)$ is $[a_g,a_h]$ if $A\cup B\subseteq\supp b$ and identity otherwise. This verifies the union equations. If $A$ is active, meaning $A\subseteq\supp b$, exactly one term on the left of the NOT equation is switched on. If $A$ is inactive both are off. The AND and output equations follow directly from the assignment. The empty-set tuple generates $K$.

Conversely suppose the image of a homomorphism into $K$ is nonabelian. Some two generator images fail to commute, for otherwise the generated image would be abelian. Fix their labels $g,h$. The corresponding table has a nonidentity entry, and the row indexed by $A$ depends only on the coset of the image of $x_{A,g}$ modulo $Z(K)$. Thus it has at most $m$ distinct rows. Its entries satisfy exactly the identities of Proposition~\ref{prop:extract}. The extracted assignment satisfies $C$.
\end{proof}

\begin{cor}\label{cor:epi}
For each finite nonabelian $H$, existence of an epimorphism onto $H$ and existence of a homomorphism with nonabelian image in $H$ are $\NP$-complete. On the hard instances the negative case has only abelian images and the positive case admits an epimorphism.
\end{cor}
\begin{proof}
Use $m=|H|$ in Theorem~\ref{thm:gap}. Noncommutation of a pair of generator images is a polynomial-time test. The other upper bound was given in Section~\ref{sec:context}.
\end{proof}

\subsection{Nilpotent sources}

Samperton and Weiß~\cite[Corollary~1.1.1 and \S2.4]{SW} give a nilpotent-source transfer for all-map counting. We spell out the presentation argument to track surjectivity, the nilpotency class and the preservation of individual maps.

\begin{prop}\label{prop:nil}
Let $H$ be finite nilpotent of class $s\ge2$ and exponent $e$. The instances in Corollary~\ref{cor:epi} can be required to present finite nilpotent groups of class at most $s$. If $H$ is a $p$-group, the sources can be finite $p$-groups. The modification preserves \emph{every} map to $H$ and to its subgroups.
\end{prop}
\begin{proof}
Impose $x^e=1$ on each generator and kill each left-nested commutator of weight $s+1$ in generators and their inverses. The number of new relators is polynomial because $s,e$ are fixed. All hold under every homomorphism to $H$. The weight-$s$ commutators in the letters now commute with every generator. Modulo the center we therefore have the analogous relations one weight lower. Induction starting at weight two gives nilpotency class at most $s$.

Write $G$ for the new group and $\gamma_i$ for its lower central series. The abelianization is finite of exponent dividing $e$. For each $i$ the map on $i$ letters given by the left-nested commutator induces a surjection
\[
             (G_{\rm ab})^{\otimes_{\Z} i}\onto\gamma_i/\gamma_{i+1}.
\]
Indeed commutator expansion in each argument is additive modulo the next term, as conjugating a term of weight $i$ changes it by a term of weight at least $i+1$. An argument in the derived group raises the weight, by $[\gamma_a,\gamma_b]\le\gamma_{a+b}$. Values generate by the definition of the series. These are the usual lower central series identities~\cite{MKS}. Each layer is consequently finite, and a $p$-group when $e$ is a power of $p$. The series terminates, giving the result.
\end{proof}

\subsection{Forcing nontrivial images to be nonabelian}

\begin{prop}\label{prop:perfect}
For a fixed nonsolvable finite $H$, nontrivial homomorphism existence is $\NP$-complete, even on presentations of perfect groups.
\end{prop}
\begin{proof}
Let $P$ be the stable term of the derived series of $H$. It is nontrivial and $P=P'$. Take $m=|H|$, the underlying set of $P$ as $J$, and adjoin the relations
\begin{equation}\label{eq:copies}
           x_{A,g} x_{A,h}=x_{A,gh}
              \qquad(A\in\I_d,\ g,h\in P)
\end{equation}
to $\C(C,m,J)$. Denote the new group by $\Gamma_C^P$. At each $A$ the generators form a homomorphic image of $P$. Every such image lies in $(\Gamma_C^P)'$ because $P$ is perfect. Together they generate the source, proving perfection.

On a satisfying assignment take $a_g=g$ in \eqref{eq:generator}. Each table is evaluated by the identity of $P$ or the trivial map, and the image contains $P$. On an unsatisfiable circuit, any homomorphism into $H$ has abelian image by the negative direction of the proof of Theorem~\ref{thm:gap}, which used no restriction on the number of labels. An abelian image of a perfect group is trivial.
\end{proof}

For example, $D_8$ and $Q_8$ both have an index-two cyclic subgroup. A nontrivial map into either exists precisely when there is a nonzero map to $C_2$. Testing whether the map can be onto the full group is already $\NP$-complete by Corollary~\ref{cor:epi}.

\section{Projections from a generating tuple}\label{sec:split}

We now retain all the information in a generating solution. Throughout this section $L$ is a nonabelian finite group of order at most $m$, $Z=Z(L)$, $Q=L/Z$, and $\pi:L\to Q$ is the quotient map. Let
\[
                 a_{A,g}\in L\qquad (A\in\I_d,\ g\in J)
\]
be the images in an epimorphism $\C(C,m,J)\onto L$. For now any finite label set $J$ is allowed. Set $\bar a_{A,g}=\pi(a_{A,g})$.

\subsection{The full row determines the central coset}

For a fixed $g$ use the vector-valued table
\[
                M_g(A,B)=\big([a_{A,g},a_{B,h}]\big)_{h\in J}.
\]
It satisfies \eqref{eq:union} by the defining relations. Two rows of this table are equal exactly when the corresponding $a_{A,g}$ have the same image in $Q$. Indeed, for the chosen commutator convention,
\begin{equation}\label{eq:central}
 [a,b]=[a',b]\quad\Longleftrightarrow\quad
                        a'a^{-1}\text{ commutes with }b .
\end{equation}
The column elements as $B,h$ vary generate $L$, proving the assertion. The table has at most $|Q|\le m$ rows up to equality. By Lemma~\ref{lem:rowop}, for each label every generator class has an equal class represented by a subset of size at most $m-1$. Thus the short classes generate $Q$.

\begin{lem}[Central splitting]\label{lem:cs}
For every wire $i$ there is an idempotent endomorphism $P_i$ of $Q$ such that
\begin{equation}\label{eq:shiftQ}
        P_i(\bar a_{A,g})=\bar a_{Ai,g}\qquad (|A|<d).
\end{equation}
Its image and kernel form an internal direct product, and their full preimages in $L$ commute elementwise. The $P_i$ commute with one another.
\end{lem}
\begin{proof}
In $L$ let
\[
 \begin{aligned}
 S_i&=\ang{a_{Ai,g}: |A|<d,\ g\in J},\\
 K_i&=\ang{a_{A,g}a_{Ai,g}^{-1}: |A|<d,\ g\in J}.
 \end{aligned}
\]
The element $a_{Bi,h}$ has equal commutators with $a_{A,g}$ and $a_{Ai,g}$, taking the latter two as first arguments. This follows from $A\cup Bi=Ai\cup Bi$. By \eqref{eq:central} the generators of $K_i$ commute with all the displayed generators of $S_i$. Also $S_iK_iZ=L$ since all short generator classes occur in $\pi(S_iK_i)$.

If $s\in S_i$ and $k\in K_i$ have the same projection, $s$ commutes with $S_i$ because it differs from $k$ by a central element. It commutes with $K_i$ as well. Thus $s\in Z$ and $\pi(S_i)\cap\pi(K_i)=1$. This proves the direct product assertion. The full preimages $S_iZ$ and $K_iZ$ still commute with each other. Project onto $\pi(S_i)$ along $\pi(K_i)$ to obtain $P_i$. The defining differences give \eqref{eq:shiftQ}.

On every generator class represented by $|A|\le m-1$ one can do two shifts by \eqref{eq:shiftQ} in either order. The results coincide by union. Since those classes generate, the endomorphisms commute on $Q$.
\end{proof}

\subsection{Simultaneous factors}

For a bit vector $\sigma\in\{0,1\}^{I}$ define
\[
   Q_\sigma=\bigcap_{\sigma_i=1}\im P_i\ \cap\
                         \bigcap_{\sigma_i=0}\ker P_i .
\]
Empty intersections mean $Q$. For a projection onto a direct factor the complementary projection sends $q$ to $qP_i(q)^{-1}$. This is an endomorphism because the two factors commute. Each $P_j$ preserves the image and kernel of $P_i$, and so does its complement. Splitting one factor at a time now gives
\begin{equation}\label{eq:Qsplit}
            Q=\prod_{\sigma\in\Sigma} Q_\sigma,\qquad
       \Sigma=\{\sigma:Q_\sigma\ne1\}.
\end{equation}
More explicitly, any factor already obtained is preserved by the next projection and its complement. Each of its elements is the product of the two projected elements, which belong to the two new intersections. These intersections commute and have trivial intersection. Induction proves \eqref{eq:Qsplit}. Factors with distinct vectors differ at a wire, so their full preimages commute by Lemma~\ref{lem:cs}. Put $r=|\Sigma|$. Then $1\le r\le\lfloor\log_2|Q|\rfloor$.

Let $q_{\sigma,g}$ be the component of $\bar a_{\varnothing,g}$ in $Q_\sigma$. Successive insertions in \eqref{eq:shiftQ} give
\begin{equation}\label{eq:components}
      \bar a_{A,g}=\prod_{\substack{\sigma\in\Sigma\\ A\subseteq\supp\sigma}}
                        q_{\sigma,g}.
\end{equation}
In each factor the tuple $(q_{\sigma,g})_{g\in J}$ generates. All the projected generator images in this factor are entries of that tuple or the identity.

\begin{figure}[ht]
\centering
\begin{tikzpicture}[font=\small,>=Latex,
 box/.style={draw=teal,rounded corners=2pt,fill=pale,minimum width=24mm,minimum height=8mm},
 edge/.style={draw=ink,semithick,-{Latex[length=1.7mm]}}]
\node[box] (q) at (0,0) {$Q$};
\node[box] (a) at (-3.1,-1.23) {$\ker P_i$};
\node[box] (b) at (3.1,-1.23) {$\im P_i$};
\node[box] (aa) at (-4.65,-3.05) {$Q_{00}$};
\node[box] (ab) at (-1.55,-3.05) {$Q_{01}$};
\node[box] (ba) at (1.55,-3.05) {$Q_{10}$};
\node[box] (bb) at (4.65,-3.05) {$Q_{11}$};
\draw[edge] (q)--(a);\draw[edge] (q)--(b);
\draw[edge] (a)--node[pos=.53,left=3pt] {$j=0$} (aa);
\draw[edge] (a)--node[pos=.53,right=3pt] {$j=1$} (ab);
\draw[edge] (b)--node[pos=.53,left=3pt] {$j=0$} (ba);
\draw[edge] (b)--node[pos=.53,right=3pt] {$j=1$} (bb);
\end{tikzpicture}
\caption{Two successive direct product splittings. The labels record the choices for $i,j$ only. Trivial factors are discarded. A generator indexed by $\{i\}$ keeps the right half, while one indexed by $\{i,j\}$ keeps only the last component.}
\label{fig:split}
\end{figure}

\subsection{Separating the factors}

\begin{lem}[Isolation]\label{lem:isolate}
Let $\Sigma$ contain $r$ distinct bit vectors. Suppose $b_\sigma$ are pairwise commuting elements of a group and one knows the products
\[
                    w_A=\prod_{\sigma:\,A\subseteq\supp\sigma}b_\sigma
                       \qquad (|A|\le r-1).
\]
Each $b_\sigma$ is a product of these elements and their inverses.
\end{lem}
\begin{proof}
For a fixed $\sigma$ choose one coordinate distinguishing it from each other vector. Let $U$ be the selected coordinates on which $\sigma$ is one, and $V$ the selected coordinates on which it is zero. Repetitions are removed. Then
\[
             b_\sigma=\prod_{B\subseteq V} w_{U\cup B}^{\,(-1)^{|B|}} .
\]
Indeed, for a vector $\tau$ containing $U$ in its support, the exponent is the sum of $(-1)^{|B|}$ over subsets of $V\cap\supp\tau$. It vanishes unless this intersection is empty. Only $\sigma$ survives. The same proof covers $r=1$.
\end{proof}

\begin{prop}\label{prop:satisfy}
Every vector in $\Sigma$ is a satisfying assignment of $C$.
\end{prop}
\begin{proof}
Fix labels $g,h$. Choose arbitrary lifts of $q_{\sigma,g}$ and $q_{\sigma,h}$ in $L$. Their commutator $c_\sigma$ is independent of the lifts. For different factors the lifts commute across factors, so the $c_\sigma$ commute pairwise. In each factor there is some choice of labels with $c_\sigma\ne1$. Otherwise its generating lifts, together with $Z$, generate an abelian full preimage. That preimage commutes with all other full preimages and hence lies in $Z$, contradicting $Q_\sigma\ne1$.

By \eqref{eq:components} the commutator at $A,B$ is the product of $c_\sigma$ over those $\sigma$ whose supports contain $A\cup B$. To see this, multiply the chosen lifts in each component, discarding central discrepancies. The commutator of the products separates because of cross-factor commutation. In particular the commutators need not be central inside their own preimages.

For a fixed gate or output, the corresponding relation at $A$ becomes
\[
             \prod_{\sigma:\,A\subseteq\supp\sigma}
                         c_\sigma^{\,e(\sigma)}=1\qquad (|A|\le d-2).
\]
Here the integer error $e(\sigma)$ is $\sigma_i\sigma_j-\sigma_k$, $\sigma_i+\sigma_k-1$ or $\sigma_o-1$, respectively. Lemma~\ref{lem:isolate} applies since $r-1\le d-2$. It gives $c_\sigma^{\,e(\sigma)}=1$ in every factor for every label pair. Select a pair with $c_\sigma\ne1$. Since the only possible exponents are $-1,0,1$, the error must vanish. This holds for every gate and the output.
\end{proof}

\section{Exact enumeration}\label{sec:count}

Return to $\Gamma_C=\C(C,m,\{1,\ldots,m\})$ with no multiplication relations on the labels. There are $N=m|\I_d|$ generators. Fix $L\le H$ nonabelian, $m\ge |H|$, and use $Z,Q,\pi$ as in Section~\ref{sec:split}.

\begin{defn}\label{def:dec}
Let $\D_r(L)$ consist of ordered tuples $(Q_1,\ldots,Q_r)$ of nontrivial subgroups of $Q$ for which multiplication is an isomorphism from the external direct product onto $Q$, and
\[
                    [\pi^{-1}(Q_i),\pi^{-1}(Q_j)]=1
                                   \quad (i\ne j).
\]
The subgroups are actual subgroups of the fixed quotient. No equivalence by automorphisms is imposed. Write $g_m(B)$ for the number of ordered generating $m$-tuples of $B$ and set
\begin{equation}\label{eq:D}
             D_r(L,m)=\sum_{(Q_1,\ldots,Q_r)\in\D_r(L)}
                               \prod_{j=1}^r g_m(Q_j).
\end{equation}
\end{defn}

The preimage condition in Definition~\ref{def:dec} matters, for example, for $L=D_8$. Its central quotient is $C_2^2$. Two distinct lines span that quotient, but their preimages do not commute. Otherwise these two abelian preimages would generate an abelian group. Thus $\D_2(D_8)$ is empty.

\subsection{Reconstructing the quotient tuple}

\begin{prop}\label{prop:reverse}
The generating tuples in $Q$ whose lifts to $L$ satisfy the relators of $\Gamma_C$ are in bijection with the following data, taken over $r\ge1$.
\begin{enumerate}[label=\textup{(\roman*)}]
\item An unordered set of $r$ distinct satisfying assignments, written in lexicographic order $\sigma_1,\ldots,\sigma_r$ on the ordered wires.
\item An element of $\D_r(L)$ in that order.
\item An ordered generating $m$-tuple in each $Q_j$.
\end{enumerate}
In this statement a generating tuple in $Q$ has length $N$. Whether its lifts satisfy the relators is independent of the lifts.
\end{prop}
\begin{proof}
All relators are products of commutators, unchanged by independent central changes of the generator images. A tuple generating $Q$ lifts to elements generating some subgroup $B$ with $BZ=L$. The equal-row proof in Section~\ref{sec:split} still applies to this lift. An element centralizing $B$ centralizes $BZ=L$. Thus full rows still correspond to classes in $Q$. The proof of Lemma~\ref{lem:cs} already uses only generation modulo $Z$. The remaining arguments in that section also use just generation of $Q$ and the lifted commutator identities. They therefore produce the asserted data. Alternatively, Lemma~\ref{lem:lift} below gives a generating lift independently.

Conversely prescribe $\bar a_{A,g}$ by \eqref{eq:components} from the three listed choices. For each fixed label $g$, its factor entries belong to different direct factors and commute. Lemma~\ref{lem:isolate} recovers each entry from the prescribed tuple. These entries generate their factors, proving generation of $Q$. Choose arbitrary lifts. Their commutators depend only on the union of the index sets, by the product calculation of Proposition~\ref{prop:satisfy}. The gate equations hold because every selected assignment satisfies them.

It remains to exclude overcounting. The projection onto the product of those selected factors with bit $i$ equal to one sends $\bar a_{A,g}$ to $\bar a_{Ai,g}$ for $|A|<d$. These elements with $|A|<d$ generate $Q$, by the same isolation argument using $|A|\le r-1$. Hence this projection is the unique endomorphism with the prescribed shifts. Its simultaneous factors with the other projections recover precisely the original subgroups, since all selected bit vectors are distinct. The projected empty-set entries recover the generating tuples. Sorting once fixes the order, so there is no factorial divisor.
\end{proof}

\subsection{The lift multiplier}

For completeness we give the finite lattice argument for generating lifts. It is a central case of the generating-tuple principle associated with Gaschütz~\cite{Gaschutz}. Compare Hall~\cite{Hall} and Brown~\cite[\S2.2]{Brown}.

\begin{lem}\label{lem:lift}
For a length-$N$ generating tuple in $Q$, the number of lifts generating $L$ depends only on $L$ and $N$. With $\mu$ the Möbius function of the subgroup lattice,
\begin{equation}\label{eq:lift}
             u_N(L)=
             \sum_{\substack{B\le L\\BZ=L}}
                  \mu(B,L)\,|B\cap Z|^N .
\end{equation}
It is positive whenever $N\ge |L|$.
\end{lem}
\begin{proof}
All entries can be lifted into $B$ precisely when $\pi(B)=Q$, since the entries generate $Q$. In this case each has $|B\cap Z|$ choices. For any subgroup $A$ the sum of $\mu(B,L)$ over $A\le B\le L$ is one for $A=L$ and zero otherwise. Applying this identity to the subgroup generated by each lift proves \eqref{eq:lift}. Positivity holds for the projection of an enumeration of $L$ padded with identities. Independence of the tuple gives it for every generating tuple.
\end{proof}

\begin{thm}[Counting formula]\label{thm:count}
For the number $c$ of satisfying assignments of $C$ and every nonabelian $L\le H$ one has
\[
 |\Epi(\Gamma_C,L)| =
     u_N(L)\sum_{r=1}^{\lfloor\log_2 |L/Z(L)|\rfloor}
                   D_r(L,m)\binom cr .
\]
All coefficients in this binomial basis are nonnegative, and the coefficient for $r=1$ is positive. As a function of the nonnegative integer $c$ with $N$ fixed, the right side is strictly increasing.
\end{thm}
\begin{proof}
Proposition~\ref{prop:reverse} counts the possible quotient lists. Lemma~\ref{lem:lift} counts the generating lifts of each, all of which obey the relators. There is only one one-factor decomposition, and $g_m(Q)>0$ since $m\ge |Q|$. Finally $\binom{c+1}r-\binom cr=\binom c{r-1}$ with the usual zero convention. The first term alone makes the increase strict.
\end{proof}

\begin{ex}[A linear formula at order eight]\label{ex:eight}
For $D_8$ the number of ordered spanning $m$-tuples in $\F_2^2$ is $(2^m-1)(2^m-2)$, by counting the two independent rows of the coordinate matrix. A tuple generating the central quotient generates the full group upon any lift, since two independent images have nontrivial commutator generating the center. The same statements hold for $Q_8$. In both cases the commutator pairing of the central quotient is nondegenerate, ruling out a two-factor decomposition with commuting preimages. For either group the exact count is
\[
                 2^N(2^m-1)(2^m-2)c .
\]
For comparison, $S_3\times S_3$ admits the two coordinate factors in its centerless quotient and hence has a positive quadratic term. Assigning just one Boolean evaluation to an arbitrary surjection would miss some solutions.
\end{ex}

\subsection{One-query inversion}

\begin{proof}[Completion of the proof of Theorem~\ref{thm:main}]
The decisions follow from Section~\ref{subsec:easy}, Corollary~\ref{cor:epi} and Proposition~\ref{prop:perfect}. For counting, take $m=|H|$ in the nonabelian case. Each subgroup lattice, list of ordered decompositions and constant in \eqref{eq:D} depends only on the fixed group. They can be obtained by finite enumeration in that group. Formula~\eqref{eq:lift} uses powers of fixed integers with exponent $N$. Consequently the count polynomial for $L=H$ is evaluable in polynomial bit time. Given its value, binary search in $[0,2^{|I|}]$ recovers $c$ by Theorem~\ref{thm:count}. This is a single metric query.

For the total number of maps, decompose by the actual image,
\begin{equation}\label{eq:all}
          |\Hom(\Gamma_C,H)|=\sum_{L\le H}|\Epi(\Gamma_C,L)|.
\end{equation}
For each abelian $L$ the summand is $g_N(L)$ because every commutator relator is automatic. This is computable from \eqref{eq:sub} with all-map counts $|A|^N$ for $A\le L$. For each nonabelian $L$ use Theorem~\ref{thm:count}. The sum is strictly increasing in $c$ because it includes $L=H$. The same binary search works. Every intermediate power, binomial coefficient and count has polynomial bit length, since the degrees are bounded in terms of $H$ and the count arguments have at most $|I|+1$ bits. Together with the upper bounds this proves the theorem.
\end{proof}

\begin{cor}\label{cor:countnil}
For fixed nonabelian nilpotent $H$, both counting hardness results persist on finite nilpotent sources of class at most the class of $H$. For a $p$-group $H$ the sources can be finite $p$-groups.
\end{cor}
\begin{proof}
Apply Proposition~\ref{prop:nil} to the counting instances. Factoring through the imposed relators is bijective on maps to $H$ and preserves their images.
\end{proof}

\section{Counting on perfect sources}\label{sec:perfect}

The multiplication relations \eqref{eq:copies} change the counting problem. Central choices that were independent in Lemma~\ref{lem:lift} now have to respect a homomorphism on each table. Perfectness removes the ambiguity, but existence of a lift still has to be proved.

\begin{thm}\label{thm:perfectcount}
On the promise that $\Gamma$ is perfect, the following statements hold for fixed finite $H$.
\begin{enumerate}[label=\textup{(\roman*)}]
\item If $H$ is solvable, $|\Hom(\Gamma,H)|=1$. Otherwise computing this count is $\shP$-complete under metric reductions.
\item If $H$ is nonperfect, $|\Epi(\Gamma,H)|=0$. For the trivial group the count is one. For nontrivial perfect $H$ computing it is $\shP$-complete under metric reductions.
\end{enumerate}
The hardness reductions output perfect presentations on all inputs. For the upper bounds the ordinary counting functions give total $\shP$ extensions.
\end{thm}

\begin{proof}
Every image of a perfect group is perfect. This proves the constant cases. In the remaining cases take the nontrivial stable derived subgroup $P$ of $H$ and use $\Gamma_C^P$ from Proposition~\ref{prop:perfect}. Let $L\le H$ be a nontrivial perfect subgroup. Use $Q=L/Z(L)$, the quotient $\pi$ and $\D_r(L)$ as before. For a subgroup $U\le Q$ put
\[
     b_L(U)=|\{\psi\in\Hom(P,L):\im(\pi\psi)=U\}|.
\]
We claim
\begin{equation}\label{eq:perfect}
 |\Epi(\Gamma_C^P,L)|=
    \sum_{r=1}^{\lfloor\log_2 |Q|\rfloor}\binom cr
     \sum_{(Q_1,\ldots,Q_r)\in\D_r(L)}
                      \prod_{j=1}^r b_L(Q_j).
\end{equation}

Given a surjection, each table defines a homomorphism $\phi_A:P\to L$. The arguments of Section~\ref{sec:split} apply to its generator images with label set $P$. Thus we have the factors $Q_\sigma$ for distinct satisfying assignments and the component rule \eqref{eq:components}. For each $\sigma$, projection of $\pi\phi_\varnothing$ onto $Q_\sigma$ gives an onto map $P\to Q_\sigma$.

We first lift these individual projections into $L$. Work in decreasing order of the size of the support. For a given $\sigma$, and for each $\tau$ whose support does not contain that of $\sigma$, choose one wire in $\supp\sigma\setminus\supp\tau$. Let $A$ consist of the selected wires. Then $|A|\le r-1$ and the active factors are precisely $\sigma$ and its strict supersets in the support ordering. Let $\eta$ be the pointwise product of the already lifted homomorphisms for the strict supersets, with empty product the trivial map. Their images commute across factors. The function
\[
                     \psi_\sigma(g)=\phi_A(g)\eta(g)^{-1}
\]
lands in $\pi^{-1}(Q_\sigma)$ and hence centralizes $\eta(P)$. Expanding $\phi_A(gh)=\phi_A(g)\phi_A(h)$ using $\phi_A=\psi_\sigma\eta$ now proves multiplicativity of $\psi_\sigma$. This constructs the required lift, including the case of maximal supports.

Two homomorphisms from $P$ to $L$ with the same projection differ pointwise by a homomorphism to the center, trivial by perfection of $P$. This proves uniqueness of the individual lifts. It also shows that every $\phi_A$ is exactly the product of the active lifts.

Conversely, choose the ordered decomposition with the assignments sorted as in Proposition~\ref{prop:reverse}, and a homomorphism counted by $b_L(Q_j)$ for each factor. Form each $\phi_A$ by multiplying its active homomorphisms. The table relations hold since the images commute across factors. The commutator equations follow from the satisfying assignments. The generated image $B$ has $BZ(L)=L$ by Lemma~\ref{lem:isolate} applied to the generator classes. Consequently
\[
                  L=L'=[BZ(L),BZ(L)]=B'\le B.
\]
The shift projections on the short generator classes recover the factors uniquely, and the lift argument recovers the chosen homomorphisms. This proves \eqref{eq:perfect}.

The coefficient of $\binom c1$ is positive for $L=P$ by the identity of $P$. Summing \eqref{eq:perfect} over actual nontrivial perfect subgroups of $H$ and adding the trivial map therefore gives an invertible count for every nonsolvable target. If $H$ itself is nontrivial perfect, the single term for $L=H=P$ suffices for epimorphisms. The bit complexity argument is the same as for Theorem~\ref{thm:count}.
\end{proof}

\begin{rem}
For the solvable-target part of the first assertion the perfect-source promise is essential. The ordinary all-map count for a nonabelian solvable target is already $\shP$-complete by Theorem~\ref{thm:main}.
\end{rem}

\section{Normal subgroups and constraints}\label{sec:applications}

\subsection{Counting kernels with and without a prescribed quotient}

Let $n_H(\Gamma)$ denote the number of normal subgroups $B$ with $\Gamma/B\cong H$, and let $n_{[m]}(\Gamma)$ count all normal subgroups of index $m$. The latter count forgets the isomorphism type. Both count actual subgroups, without taking orbits under automorphisms of the source. These counts are classical. See Matei and Suciu~\cite[\S8.4, equation (8.7) and Theorem~8.5]{MSHall} for the relation with Hall invariants and explicit formulas at index $pq$. We study their complexity in the presentation length.

\begin{thm}\label{thm:index}
For fixed $H$, computing $n_H$ is in $\FP$ if $H$ is abelian and is $\shP$-complete under metric reductions otherwise. For each fixed integer $m\ge1$, computing $n_{[m]}$ is in $\FP$ if every group of order $m$ is abelian and is $\shP$-complete under metric reductions otherwise.
\end{thm}
\begin{proof}
Choose one representative of each isomorphism type of order $m$ in a fixed finite list $\mathcal H_m$. The isomorphisms $\Gamma/B\to H$ for a given kernel form a free transitive $\Aut(H)$-set under postcomposition. Hence
\begin{equation}\label{eq:kernel}
 n_H(\Gamma)=\frac{|\Epi(\Gamma,H)|}{|\Aut(H)|},
 \qquad
 n_{[m]}(\Gamma)=\sum_{H\in\mathcal H_m}n_H(\Gamma).
\end{equation}
For membership in $\shP$, guess the type where needed and an epimorphism tuple. Require the tuple to be lexicographically least among its postcompositions by all automorphisms of the representative. This takes polynomial time because the whole list and its automorphism groups are fixed. There is exactly one accepted tuple per kernel.

The abelian cases follow from Section~\ref{subsec:easy}. For a single nonabelian type, multiplication by $|\Aut(H)|$ recovers the epimorphism count. For all types of order $m$, use the \emph{same} $\Gamma_C$ with $m$ labels for every term of \eqref{eq:kernel}. At fixed $N$ the abelian contributions are constant in $c$. Each nonabelian contribution is strictly increasing by Theorem~\ref{thm:count}. If there is at least one such term, the sum can be inverted by the same binary search. All denominators are constants and can be cleared before comparison.
\end{proof}

For example, order eight permits three abelian types as well as $D_8$ and $Q_8$. The all-type count is hard even though every $\Gamma_C$ with enough generators already has abelian quotients of that order. Testing positivity of the total count on these instances cannot implement the counting reduction.

\begin{prop}\label{prop:typed}
Let $H$ be finite nonabelian. If $\D_2(H)=\varnothing$ and every homomorphism $H\to Z(H)$ is trivial, then computing $n_H$ is $\shP$-complete under parsimonious reductions. This includes all centerless directly indecomposable nonabelian groups.
\end{prop}
\begin{proof}
Use $m=|H|$, labels in $H$ and the multiplication tables \eqref{eq:copies} of $H$ in addition to the commutator relations. For a surjection onto $H$, Section~\ref{sec:split} gives just one factor. Indeed any splitting with at least two factors would give a member of $\D_2(H)$ by grouping all but one together. That grouping preserves the commutation condition, since the preimage of the product is generated by the constituent preimages.

The empty-set table gives an endomorphism $\eta$ of $H$ whose image $B$ satisfies $BZ(H)=H$. Thus $B$ is normal and $H/B$ is a quotient of $Z(H)$. If nontrivial, it would have a quotient of prime order embedding into $Z(H)$, contradicting the hypothesis. Hence $\eta$ is an automorphism. Each other table agrees modulo $Z(H)$ with $\eta$ or the trivial map by \eqref{eq:components}. The pointwise difference is a homomorphism into $Z(H)$ and so is trivial. Consequently the epimorphisms are exactly the maps from a satisfying assignment by \eqref{eq:generator} followed by an automorphism. The singleton tables recover the assignment, and the empty-set table recovers the automorphism. Equation~\eqref{eq:kernel} gives precisely $c$ kernels. The verifier in Theorem~\ref{thm:index} gives membership.
\end{proof}

\subsection{Surjective assignments for the multiplication relation}

The surjective constraint satisfaction problem requires the variables collectively to use every domain element. See Chen~\cite{Chen,ChenGlobal} for general approaches. For a group $H$ consider the single ternary relation
\[
                      R_H(x,y,z)\quad\Longleftrightarrow\quad xy=z.
\]
A list of values generating $H$ need not itself include every element. The following translation supplies all missing products without adding choices to the count.

For counting, Chen~\cite[Theorem~5.3 and Corollary~5.5]{ChenCount} already gives a Turing reduction from unrestricted to surjective counting on a fixed relational template. For the multiplication relation one can first encode presentations by prefix products as below. Combined with~\cite{SW}, this gives Turing hardness in the nonabelian cases. Our construction gives a one-query reduction.

There is also prior machinery for the decision problem in small cases. For $H=D_8,Q_8$ the criterion of Chen~\cite[Theorem~3.4]{Chen} applies together with the hardness of equations with constants~\cite{GR}. To check the criterion, a polymorphism preserving multiplication is a homomorphism $H^j\to H$. Its coordinate images commute across coordinates. If a coordinate map is an automorphism, the others have central image. The diagonal map is then onto modulo the center, hence onto by Example~\ref{ex:eight}. Otherwise every coordinate image is a proper quotient of $H$, elementary abelian of exponent dividing two, and their commuting product contains only elements of order at most two. Thus whenever the diagonal misses a value, the full image lies in a single fixed proper subset. This is Chen's diagonal-cautious condition. The encoding of constant equations uses unary pins and prefix products. The direct proof below works for every finite group.

\begin{cor}\label{cor:csp}
For the fixed template $(H,R_H)$ the surjective constraint satisfaction problem is in $\PP$ for abelian groups and $\NP$-complete for nonabelian groups. Counting surjective assignments is $\shP$-complete under metric reductions for every nonabelian group.
\end{cor}
\begin{proof}
Start with the variables for the generators of a finite presentation. Impose $R_H(e,e,e)$, forcing the identity, and $R_H(x,x^{-},e)$ for a new inverse variable for each generator. For each relator compute prefix products from $e$ by successive constraints, using $e$ as the last output. An empty relator needs no condition. Each valid generator tuple extends uniquely through these constraints.

Write $h=|H|$. Also evaluate every word of length at most $h$ in generators and inverse letters by successive product constraints, retaining their outputs as variables. This costs polynomial size for fixed $h$. For any tuple, every element of the subgroup generated by its values has a shortest word of length at most $h-1$. Indeed the walk of prefix products has no repeated vertex. All values in the extended assignment belong to this subgroup and every element of the subgroup occurs. The extension remains unique. Surjective solutions therefore correspond bijectively to epimorphisms. Theorem~\ref{thm:main} and the direct verification of assignments give the hardness and membership statements.

For an abelian group, enumerate a choice of a variable for each domain element and prescribe that value to it. There are at most $n^h$ choices on $n$ variables. Test each resulting system of linear congruences on the cyclic factors of $H$ by Smith form, adjoining a multiple of the modulus as a slack variable in each equation. A solution for some choice is exactly a surjective solution. This enumeration can count a solution several times, so the argument here concerns abelian decision only.
\end{proof}

\section{Deciding the existence of a quotient of fixed order}\label{sec:normal}
\markboth{\thesection\quad Quotients of fixed order}{}

At order eight, either specified nonabelian type gives an $\NP$-complete decision problem. Allowing any type of that order gives a polynomial-time problem. This distinction persists for small thresholds.

\begin{thm}\label{thm:order}
Fix $m\ge1$. The group input is a finite presentation of $\Gamma$.
\begin{enumerate}[label=\textup{(\roman*)}]
\item If every group of order $m$ is nilpotent, then existence of a normal subgroup of index $m$ is decidable in polynomial time. More generally, given $t\ge1$ in unary one can compute $\min\{t,n_{[m]}(\Gamma)\}$ in polynomial time.
\item If some group of order $m$ is nonnilpotent, then testing $n_{[m]}(\Gamma)\ge t$ is $\NP$-complete for each fixed $t\ge1$ and for variable $t$ in unary.
\item Suppose $p,q$ are distinct primes, $p$ divides $m$ exactly once and $q^d\mid m$ for some $d\ge1$ with $p\mid q^d-1$. Then computing $n_{[m]}$ is $\shP$-complete under parsimonious reductions.
\end{enumerate}
\end{thm}

For $m=2q$ with $q$ an odd prime, the decision hardness at threshold one already follows from the dihedral construction of Elder, Shen and Weiß~\cite[Definition~3.5 and \S3]{ESW}. In their presentation the relations $a^2=d^q=adad=1$ kill $d$ in the abelianization, and all remaining generators have order dividing two. The cyclic quotient of order $2q$ is therefore excluded. The only other type is dihedral, since the Sylow $q$-subgroup is normal and an involution outside it acts either trivially or by inversion.

\subsection{The arithmetic criterion}

We recall the classical nilpotent number criterion~\cite{Paz,PS,Crew} and include the group argument. We use the characterization of finite nilpotent groups by normality of all Sylow subgroups. Such groups are direct products of their Sylow subgroups. Write $v_p(m)$ for the exponent of $p$ in $m$.

\begin{lem}\label{lem:arithmetic}
There exists a nonnilpotent group of order $m$ precisely when
\begin{equation}\label{eq:cross}
 p q^d\mid m,\qquad p\mid q^d-1
 \quad\text{for distinct primes }p,q\text{ and some }d\ge1 .
\end{equation}
Every group of order $m$ is abelian precisely when \eqref{eq:cross} fails and $m$ is cube-free.
\end{lem}
\begin{proof}
Given \eqref{eq:cross}, replace $d$ by the least positive exponent with $q^d\equiv1\bmod p$. This can only decrease $d$. Let
\begin{equation}\label{eq:frob}
    H=(\F_{q^d},+)\rtimes C_p ,
\end{equation}
where a generator acts by multiplication by an element of order $p$ in the multiplicative group of the field. The Sylow $p$-subgroup does not centralize the Sylow $q$-subgroup. Taking a direct product with a cyclic group of order $m/|H|$ gives the desired example.

Conversely suppose \eqref{eq:cross} fails. The same holds for every divisor of $m$. If a nonnilpotent group $K$ of order dividing $m$ exists, choose one of least order. All proper subgroups and proper quotients of $K$ are nilpotent. We first prove that $K$ has a normal maximal subgroup.

In a finite nilpotent group any proper subgroup $U$ is properly contained in its normalizer. Indeed take the first term of the upper central series not contained in $U$. Every element of that term normalizes $U$ because its commutators lie in the preceding term. In particular maximal subgroups of such groups are normal.

Suppose no maximal subgroup of $K$ is normal. If two distinct maximal subgroups $M_1,M_2$ have nontrivial intersection, choose such a pair with $D=M_1\cap M_2$ of largest order. If $D$ is normal, $K/D$ is nilpotent and $M_1/D$ is normal, a contradiction. Otherwise $N_K(D)$ lies in a maximal subgroup $M$. For $i=1,2$ we have
\[
                   D<N_{M_i}(D)\le M_i\cap M
\]
by nilpotence of $M_i$. Maximality of $|D|$ forces $M_1=M=M_2$, again impossible. Hence distinct maximal subgroups meet trivially.

Each maximal subgroup $M$ is self-normalizing under our supposition. Its conjugates account for $|K|(1-1/|M|)$ nonidentity elements. This is at least $|K|/2$ since $K$ is noncyclic and no maximal subgroup is trivial. Two conjugacy classes would exceed $|K|-1$ in total. One class supplies strictly fewer than $|K|-1$ elements, since $M$ is proper. Every element lies in a maximal subgroup as $K$ is noncyclic. This proves the asserted normality of some maximal subgroup.

Take such a subgroup $M$. It is nilpotent, and its index is a prime $p$ since $K/M$ has no proper nontrivial subgroup. For $q\ne p$ dividing $|K|$ the Sylow $q$-subgroup $R$ of $M$ is characteristic there and hence normal in $K$. It is also a Sylow subgroup of $K$. A Sylow $p$-subgroup $P$ of $K$ centralizes $R$. Otherwise the image of $P$ in $\Aut(R)$ contains an automorphism of order $p$. If its fixed subgroup has order $q^b$ and $|R|=q^a$, counting orbits gives $q^a\equiv q^b\bmod p$ with $b<a$. This contradicts the failure of \eqref{eq:cross} with $d=a-b$. Thus $K$ is the direct product of $P$ and the other Sylow subgroups, a contradiction.

Groups of prime order or prime-squared order are abelian. Hence a nilpotent group of cube-free order is abelian. If $q^3\mid m$, the upper unitriangular three-by-three matrices over $\F_q$ give a nonabelian group of order $q^3$. Multiply by a cyclic factor to reach order $m$.
\end{proof}

\subsection{Counting up to a unary threshold}

\begin{proof}[Proof of Theorem~\ref{thm:order}\textup{(i)}]
First let $m=p^k$ with $k\ge1$ and put $b=\dim_{\F_p}\Hom(\Gamma,C_p)$. Compute $b$ from the exponent-sum matrix. If $b\ge k$, then
\begin{equation}\label{eq:many}
                         n_{[p^k]}(\Gamma)\ge p^{b-k}.
\end{equation}
Take a basis $\chi_1,\ldots,\chi_b$ of the characters, fix the first $k-1$ as coordinates and take the last coordinate to be $\chi_k$ plus any combination of $\chi_{k+1},\ldots,\chi_b$. The coordinates are independent, giving an epimorphism to $C_p^k$. Distinct choices have different spans and hence different kernels. Indeed the characters vanishing on the kernel are exactly the span of the coordinates, by factoring through the quotient.

If this bound reaches $t$, return $t$. Otherwise $p^b\le p^k t$, including the case $b<k$. For each group $B$ of order $p^k$, enumerate all maps to $B$ through a tower starting with the trivial group and ending with $B$, each step a central extension by $C_p$. Such a tower exists by repeatedly taking a central subgroup of order $p$ in the current nontrivial quotient. All tables and sections can be fixed in advance.

For one step, take a map to the lower group and choose arbitrary lifts of its generator images. The value of each relator is a power of a fixed generator of the central kernel. Varying a generator lift by a central power changes the exponent for each relator by the corresponding exponent sum times the exponent of the correction. Thus the valid lifts form an affine system over $\F_p$ whose homogeneous solution space is $\Hom(\Gamma,C_p)$. Each system is inconsistent or has exactly $p^b$ solutions, individually enumerable by linear algebra. There are at most $(p^b)^k$ maps per type at each level. This is polynomial in the input length and $t$ since $k$ is fixed. Retain the surjective tuples and count once per kernel as in Theorem~\ref{thm:index}.

For general $m$ in part \textup{(i)}, nilpotence gives
\[
                    n_{[m]}(\Gamma)
                    =\prod_{p\mid m} n_{[p^{v_p(m)}]}(\Gamma).
\]
Each quotient of order $m$ has canonical projections onto its Sylow factors. Conversely the product map from independent choices of prime-power quotients is onto, since its image order is divisible by each of the pairwise coprime factor orders. From the intersection of the kernels one recovers each kernel by the canonical projections. Multiply the capped counts, capping at $t$ after each multiplication. A zero factor still yields zero. The empty product gives the case $m=1$.
\end{proof}

\subsection{Forcing a nonabelian image by its order}

\begin{proof}[Proof of Theorem~\ref{thm:order}\textup{(ii)}]
Use \eqref{eq:cross} with $d$ least for the chosen pair and $H$ as in \eqref{eq:frob}. Put $s=m/|H|$. Write $X_C$ for $\C(C,m,H)$ with the multiplication relations \eqref{eq:copies} for the label group $H$. This time $H$ is solvable. Its abelianization is $C_p$. Indeed multiplication by the acting scalar minus one is invertible, so the commutators with the complement generate the entire additive group. The abelianization of $X_C$ therefore has exponent dividing $p$, since $X_C$ is generated by images of the tables of $H$.

Use the source
\begin{equation}\label{eq:untype}
                            Y_C=X_C\times C_s .
\end{equation}
Add one generator of order dividing $s$ commuting with all old generators. This presents the indicated direct product, also for $s=1$. For a satisfying input, \eqref{eq:generator} with $a_g=g$ gives an epimorphism $X_C\onto H$. Its product with the identity on $C_s$ gives a quotient of order $m$.

On an unsatisfiable circuit, every image of $X_C$ in a group of order $m$ is abelian by the extraction argument of Theorem~\ref{thm:gap}. It is therefore a $p$-group. The cyclic image has order dividing $s$. Since the images commute, the $q$-part of the order of their product is at most $q^{v_q(s)}$, strictly smaller than $q^{v_q(m)}$. There can be no quotient of order $m$.

For fixed $t$ replace $X_C$ by its $t$-fold direct power, imposing commutation between copies. On positive instances the $t$ projections give distinct kernels by using the epimorphism on just one copy. On negative instances the image of the direct power is still a $p$-group. Hardness for variable $t$ follows already at one. For membership with unary $t$, guess $t$ distinct accepted certificates from the verifier of Theorem~\ref{thm:index} and check distinctness. There is only one such certificate per kernel.
\end{proof}

\subsection{When there is one kernel per satisfying input}

\begin{proof}[Proof of Theorem~\ref{thm:order}\textup{(iii)}]
Keep \eqref{eq:untype} and assume $v_p(m)=1$. First, every proper quotient of $H$ is cyclic. The scalar of order $p$ generates the full field over $\F_q$, since containment in a smaller field of order $q^e$ would imply $p\mid q^e-1$ with $e<d$. Its action on the additive group $V$ is irreducible, because a stable subspace is closed under the field generated by the scalar. A normal subgroup meeting $V$ nontrivially thus contains $V$. One meeting $V$ trivially centralizes $V$, since their commutator lies in their intersection. The centralizer of $V$ is $V$ by faithfulness, proving the claim.

In a quotient of $Y_C$ of order $m$ let $L$ be the image of $X_C$. It is nonabelian by the order argument just given. Apply Section~\ref{sec:split} to $X_C\onto L$ with label set $H$. In the decomposition of $Q=L/Z(L)$, each nontrivial $Q_\sigma$ is a quotient of $H$ by projecting the empty-set table onto that factor. No $Q_\sigma$ can be cyclic. Its full preimage would then be generated by the center and one element, hence abelian. Commuting with the other full preimages as well, it would lie in the center. Thus every factor is isomorphic to $H$. There is exactly one factor because $|Q|$ divides $m$ and $p$ occurs just once.

The empty-set table gives a homomorphism $\eta:H\to L$ inducing an isomorphism onto $Q$. Each other table projects either to the same map or to the trivial map, according to the single satisfying vector $\sigma$ in \eqref{eq:components}. In either case the difference from $\eta$ or from the trivial map is a homomorphism to $Z(L)$, since the two maps agree modulo the center. This difference vanishes. Indeed $H_{\rm ab}=C_p$ while $p$ does not divide $|Z(L)|$. Hence the tables are exactly the active copies of $\eta$ and the inactive trivial maps. They generate $L=\eta(H)\cong H$.

The cyclic image has order at most $s$, and the whole quotient has order $|H|s$. Thus the cyclic image has full order $s$ and intersects $L$ trivially. The kernel on $Y_C$ is the kernel on $X_C$ times the trivial subgroup of $C_s$. Once $\sigma$ is given, this kernel is independent of the identification of $L$ with $H$. Conversely one recovers every bit of $\sigma$ by testing whether the corresponding singleton table is killed, since $\eta$ is injective. Each satisfying assignment gives a quotient by part \textup{(ii)}. We have proved $n_{[m]}(Y_C)=c$.
\end{proof}

Every square-free $m$ admitting a nonabelian group satisfies part \textup{(iii)} by Lemma~\ref{lem:arithmetic}. So does every $m>2$ congruent to $2$ modulo $4$, taking $p=2$ and any odd prime divisor $q$. The first example is $m=6$ with $H=S_3$. The construction does not require $X_C$ to be finite. At $m=24$ one can take $p=3$, $q=2$ and $d=2$. Section~\ref{sec:index} will give a different construction at this index with finite solvable sources.

\subsection{Thresholds written in binary}

\begin{cor}\label{cor:pp}
For fixed $m$, testing $n_{[m]}(\Gamma)\ge t$ with $t$ in binary is in $\PP$ if every group of order $m$ is abelian and is $\mathsf{PP}$-complete otherwise, under polynomial-time many-one reductions.
\end{cor}
\begin{proof}
The easy case follows from Theorem~\ref{thm:index}. Use the strict majority definition of $\mathsf{PP}$~\cite{Gill}. If the kernel verifier uses $\ell$ witness bits, handle $t=0$ and $t>2^\ell$ directly. On one half of $2^{\ell+1}$ branches run that verifier. On the other accept exactly $2^\ell-t+1$ branches by comparing their indices with this number. Strict majority is equivalent to the desired inequality.

For hardness, take a circuit on $a\ge1$ bits and ask whether it accepts more than $2^{a-1}$ input strings. This problem is $\mathsf{PP}$-complete directly by representing the polynomial-time predicate on its random bits as a circuit. Let $F_N(c)$ be the strictly increasing rational expression for the total index count in the proof of Theorem~\ref{thm:index}. Return $\Gamma_C$ and threshold $\lfloor F_N(2^{a-1})\rfloor+1$. The actual count is integral, and the threshold is computable in polynomial bit time. This is the required majority test.
\end{proof}

Thus at index eight a unary threshold has a polynomial-time algorithm while a binary threshold is $\mathsf{PP}$-complete. At index six the existence problem alone is already $\NP$-complete.

\section{Quotients of order eight}\label{sec:small}

This section gives an independent reduction for the two nonabelian groups of order eight. Here one can prescribe a subgroup on which \emph{every} epimorphism to a nonabelian group of order eight is an isomorphism. This allows us to count kernels by retractions. In Section~\ref{sec:index} an automorphism of order three removes the remaining multiplicity.

\subsection{A space of symmetric forms}

Work over $k=\F_2$. Given $C$ with $c$ satisfying inputs, we construct a vector space $V$, a vector $a\in V$, a space $Z$ and a symmetric bilinear map $B:V\times V\to Z$. We require
\begin{align}
 &\ang{B(u,x):u,x\in V}=Z,\quad
 \{u:B(u,V)=0\}=0,\quad B(a,a)\ne0,\label{eq:full}\\
 &|\{\lambda\in Z^*:\rank(\lambda B)=1\}|=c .\label{eq:rank}
\end{align}
Furthermore, each rank-one form in \eqref{eq:rank} must be $f\otimes f$ with $f(a)=1$. We give the details since the normalization, including in the zero-count case, is important. For background on the use of homogeneous equations in complexity reductions see Grenet, Koiran and Portier~\cite{GKP}.

Use one coordinate for each wire and an extra coordinate $0$. On symmetric matrices in these coordinates impose the homogeneous linear conditions
\begin{equation}\label{eq:mat}
\begin{aligned}
 M_{ii}&=M_{0i} &&(i\text{ a wire}),\\
 M_{ij}&=M_{0\ell} &&(\ell=i\wedge j),\\
 M_{0i}+M_{0\ell}&=M_{00} &&(\ell=\neg i),\\
 M_{0o}&=M_{00} &&(o\text{ the output}).
\end{aligned}
\end{equation}
Every nonzero symmetric rank-one matrix over $k$ is uniquely $ff^{\mathsf T}$ for a nonzero column $f$. Its row and column spaces give the same line and the only nonzero scalar is one. The diagonal equations force $f_0=1$, since otherwise $f_i^2=0$ for every wire. The other equations are now exactly the gates and the true output condition. Conversely each satisfying input gives one such matrix.

Let $\mathcal M$ be the solution space. If $M\mapsto M_{00}$ vanishes on it, there are no rank-one solutions. In that case replace the space by the span of the two-by-two identity matrix, with first coordinate labelled $0$. It still contains no rank-one matrix and evaluation at $(0,0)$ is now nonzero.

Regard the resulting matrices as forms on the coordinate space and quotient the space of vectors by their common radical, obtaining $V$. All forms descend, with ranks unchanged, as can be seen by extending a basis of the common radical to a basis of the coordinate space. Put $a$ equal to the image of the coordinate vector at $0$, let $Z=\mathcal M^*$ and define $B(u,x)(M)=M(u,x)$. Its values span $Z$ since a form annihilated by all evaluations is zero. The common radical has been removed and evaluation at $(a,a)$ is nonzero. Identifying $Z^*$ with $\mathcal M$ proves \eqref{eq:full} and \eqref{eq:rank}, including the normalization. All operations use linear systems of polynomial size over $k$.

\subsection{Two central extensions}

Set $E=V\oplus V$. For $\eps\in\{0,1\}$ define $G_\eps$ on $E\oplus Z$ by the law
\begin{align}
 (w,z)(w',z')&=(w+w',z+z'+C_\eps(w,w')),\label{eq:law}\\
 C_\eps((u,v),(x,y))&=B(u,y)+\eps\big(B(u,x)+B(v,y)\big).\label{eq:co}
\end{align}
Bilinearity gives the cocycle identity by expanding $C_\eps(w+w',w'')$ and $C_\eps(w,w'+w'')$, proving associativity. Zero is the identity, and $(w,z+C_\eps(w,w))$ is the inverse of $(w,z)$. The commutator is central and, in $Z$, equals
\begin{equation}\label{eq:beta}
 \beta((u,v),(x,y))=C_\eps((u,v),(x,y))+C_\eps((x,y),(u,v))
                  =B(u,y)+B(v,x).
\end{equation}
Its values span $Z$ and its radical is zero by \eqref{eq:full}, testing the two coordinates separately. Consequently $G_\eps'=Z(G_\eps)=Z$ and $G_\eps/Z=E$. In particular the group has class exactly two.

These groups have polynomial-length presentations constructible from the forms. Take central involutory generators for a basis of $Z$, and lifts $(w,0)$ of a basis of $E$. Impose their commutators by \eqref{eq:beta} and their squares by $C_\eps(w,w)$. The coordinate model satisfies all relations and is generated by these elements. Commuting generators into a fixed order and reducing all squares gives at most $2^{\dim E+\dim Z}$ words, exactly the size of the model. Hence no further relations are needed. This also supplies a polynomial procedure to write an arbitrary coordinate tuple as a word by correcting its central component.

Let $S_\eps$ be generated by $s_1=(a,0,0)$ and $s_2=(0,a,0)$ in $(u,v,z)$ coordinates. Their commutator is the nonzero $B(a,a)$ and their squares both equal $\eps B(a,a)$. The subgroup consists of the eight elements
\[
             (\alpha a,\delta a,\zeta B(a,a)),\qquad
                   \alpha,\delta,\zeta\in k.
\]
We use $(\alpha,\delta,\zeta)$ as its coordinates. Its law is \eqref{eq:law} with ordinary multiplication in $k$ in place of $B$. For $\eps=0$ the two generators are involutions with product of order four, giving $D_8$. For $\eps=1$ both generators square to the same central involution and each conjugates the other to its inverse, giving $Q_8$.

\subsection{Every nonabelian quotient of order eight splits on the specified copy}

\begin{thm}\label{thm:small}
Write $r=\dim V$. Every epimorphism $G_\eps\onto K$ to a nonabelian group of order eight restricts to an isomorphism $S_\eps\to K$. The number of its possible kernels, over all such $K$, is exactly
\[
                                  2^{2r-2}c .
\]
In particular, testing for an epimorphism onto $D_8$ or onto $Q_8$ is $\NP$-complete even for finite class-two $2$-groups specified by the presentations above.
\end{thm}
\begin{proof}
A nonabelian group $K$ of order eight has center of order two. The center is nontrivial by the class equation and $K/Z(K)$ cannot be cyclic, since a central extension with cyclic central quotient is abelian. Thus $K/Z(K)\cong k^2$ and $K'=Z(K)\cong k$. Its commutator pairing on $k^2$ is alternating and nondegenerate by the definition of the center.

An epimorphism induces a nonzero $\lambda:Z\to k$ on derived groups and a surjection $P:E\to k^2$ on their quotients. Pulling the commutator pairing back along $P$ gives $\lambda\beta$, with radical $\ker P$ and rank two. By \eqref{eq:beta} its matrix is
\[
                      \begin{pmatrix}0&\lambda B\\ \lambda B&0\end{pmatrix}.
\]
Its rank is twice that of $\lambda B$. Hence $\lambda B=f\otimes f$ with $f(a)=1$. The images of $s_1,s_2$ have nontrivial commutator, so their images modulo the center form a basis and their commutator generates the center. This proves the restriction assertion.

Postcompose with the inverse of this restriction. The resulting map is a retraction to $S_\eps$, meaning that it fixes $S_\eps$ pointwise. The normalization depends only on the kernel, since the quotient map restricted to $S_\eps$ is an isomorphism onto the quotient. Thus each kernel gives exactly one retraction.

For a normalized map, the radical just computed is $\ker f\oplus\ker f$. Since $P$ is fixed on the distinguished pair, $P(u,v)=(f(u),f(v))$. For every admissible $\lambda$ a retraction is given by
\begin{equation}\label{eq:ret}
                (u,v,z)\longmapsto
                (f(u), f(v), \lambda(z)+h(u,v)),
\end{equation}
where $h:E\to k$ is any linear form zero on $(a,0)$ and $(0,a)$. Indeed $\lambda C_\eps$ is the target cocycle on the projected arguments by $\lambda B=f\otimes f$. This checks the entire product law, including the squares. The normalization uses $\lambda(B(a,a))=1$. Conversely any two such lifts with the same $P$ and $\lambda$ differ by a central homomorphism vanishing on $Z$ and on $S_\eps$, hence by exactly such a linear form $h$. There are $2^{2r-2}$ choices for it and $c$ choices for $\lambda$, proving the count and the decision reduction.
\end{proof}

The epimorphism count to $S_\eps$ is the displayed kernel count times $|\Aut(S_\eps)|$. An abelian quotient of order eight must be elementary abelian because $G_\eps^{\rm ab}=E$. Thus the number of all normal subgroups of index eight is obtained by adding
\[
                   \frac{(2^{2r}-1)(2^{2r}-2)(2^{2r}-4)}
                        {(8-1)(8-2)(8-4)}
\]
to $2^{2r-2}c$. The numerator counts ordered independent triples of linear forms on $E$, and the denominator counts changes of basis of the quotient. This term vanishes when $r=1$.

\section{A parsimonious index-24 reduction}\label{sec:index}

The factor $2^{2r-2}$ in Theorem~\ref{thm:small} comes from linear maps into a center. We eliminate them by imposing an action with no nonzero invariant linear forms. The same action rules out abelian images of order eight within a quotient of order $24$.

Use $G=G_1$ and $S=S_1\cong Q_8$ from Section~\ref{sec:small}. Define
\[
               T(u,v,z)=(v,u+v,z),\qquad D(u,v)=(v,u+v).
\]
Then $D^2+D+I=0$ on $E$, so $D^3=I$ and $D-I$ is invertible. In characteristic two the full cocycle is preserved, since
\begin{align*}
 C_1(D(u,v),D(x,y))
   &=B(v,x+y)+B(v,y)+B(u+v,x+y)\\
   &=B(u,y)+B(u,x)+B(v,y).
\end{align*}
Thus $T$ is an automorphism of order three preserving $S$. Denote its restriction by $T_S$. In the coordinates of $S$ the action sends $(\alpha,\delta,\zeta)$ to $(\delta,\alpha+\delta,\zeta)$, independently of $C$.

\begin{lem}\label{lem:eqret}
There are exactly $c$ retractions $\rho:G\to S$ with $\rho T=T_S\rho$.
\end{lem}
\begin{proof}
In \eqref{eq:ret} the first two coordinates are equivariant by linearity of $f$. The third requires $hD=h$, which is equivalent to $h=0$ because $D-I$ is invertible. Conversely this choice always works. The $c$ choices for $\lambda$ are unchanged.
\end{proof}

Let $t$ generate a cyclic group of order three acting by $T$. Form
\[
             W=G\rtimes\ang t,\qquad W_0=S\rtimes\ang t\le W .
\]
The isomorphism type of $W_0$ is fixed, of order $24$. Adjoin to the presentation of $G$ the generator $t$, the relation $t^3=1$ and $tgt^{-1}=T(g)$ on its generators. The words for $T(g)$ are obtained from the coordinates as above. Moving powers of $t$ to the right gives at most $3|G|$ elements. The map to the specified semidirect product is onto, so this is a polynomial-length presentation of precisely $W$.

\begin{thm}[Exact index count]\label{thm:pars}
For every circuit $C$, the group $W$ constructed above satisfies
\[
      n_{[24]}(W)=n_{W_0}(W)=c,\qquad
      |\Epi(W,W_0)|=|\Aut(W_0)|\,c .
\]
Counting normal subgroups of index $24$ and counting normal subgroups with quotient of type $W_0$ are both $\shP$-complete under parsimonious reductions. The reductions give finite solvable groups with a normal class-two $2$-subgroup of index three.
\end{thm}
\begin{proof}
Let $N\trianglelefteq W$ have index $24$ and put $K=W/N$. The image $A$ of $G$ is a normal $2$-subgroup and $K/A$ has order dividing three. Consequently $|A|=8$ and $|K/A|=3$.

If $A$ is abelian, it is a quotient of $E=G/G'$ and hence an $\F_2$-space of dimension three. Conjugation by the image of $t$ induces on $A$ a linear map satisfying $X^2+X+1=0$ because the map $E\onto A$ is equivariant. This polynomial is irreducible over $\F_2$. Thus $A$ is a vector space over $\F_2[X]/(X^2+X+1)\cong\F_4$, contradicting its odd binary dimension.

It follows from Theorem~\ref{thm:small} that $S$ maps isomorphically to $A$. The image of $t$ generates $K/A$, so $W_0$ surjects onto $K$. Both groups have order $24$, hence the restriction is an isomorphism. Inverting it identifies the quotient map with a retraction onto $W_0$. As before this gives one retraction for each kernel, and every retraction has kernel of the required index.

A retraction $W\to W_0$ fixes $t$ and sends $G$ into $S$, since its composite on $G$ with $W_0\to W_0/S$ has image of order dividing both a power of two and three. Its restriction to $G$ is therefore a $T$-equivariant retraction to $S$. Conversely every such retraction extends uniquely by fixing $t$, as equivariance is exactly the conjugation relation. Lemma~\ref{lem:eqret} proves the first count, and \eqref{eq:kernel} proves the second. Membership in $\shP$ is given by the least-tuple verifier in Theorem~\ref{thm:index}. Composition with the parsimonious circuit reduction proves completeness.
\end{proof}

\subsection*{Scope}

The fixed-target classifications use the size of the target as a constant in the degree of a polynomial. The reduction of Theorem~\ref{thm:pars} has the additional feature that all source groups are finite and given by short presentations. Even in that construction a multiplication table of the source may have exponential size. The one-query classification for arbitrary fixed indices leaves open which other indices admit a parsimonious construction with comparable restrictions on the source.

\end{document}